\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{navy}{HTML}{17385F}
\usepackage[colorlinks=true,allcolors=navy]{hyperref}
\hypersetup{pdftitle={Worst-Case Shellsort with a Fixed Pass Budget},
 pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\title{Worst-Case Shellsort with a Fixed Pass Budget}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle

\begin{abstract}
We determine the optimal exponent of the worst-case comparison count
of Shellsort with at most $p$ passes for every fixed positive integer $p$.
The minimum over decreasing gap tables is $\Theta_p(n^{1+a_p})$,
where a finite recurrence gives the rational number $a_p$.
In particular, the exponents for three, four and five passes are
$5/3$, $11/7$ and $35/23$. For the lower bound, a sinusoidal
perturbation forces a product inequality for the gaps in each range
of distances. For the upper bound, explicit powers of linear
polynomials give gaps whose nonnegative sums cover all sufficiently
large distances at each required prefix. We also prove that the
logarithm of the optimal cost per key is asymptotic to
$(\log n)/\sqrt p$ when $p$ tends to infinity with
$p=o((\log n/\log\log n)^2)$.
\end{abstract}

\section{The problem and the recurrence}

Shellsort~\cite{shell} performs an insertion sort on each residue class
of positions modulo a gap $h$, then repeats with the next gap.
For $n\ge2$ and an integer $p\ge1$, let $W_p(n)$ be the minimum,
over strictly decreasing tables of at most $p$ positive integer gaps
below $n$ ending in $1$, of the maximum number of key comparisons
over permutations of $n$ distinct keys. The table may depend on $n$
and is fixed before seeing the input. We use straight insertion and
count unsuccessful comparisons as well as comparisons that cause shifts.
All logarithms are natural unless a base is indicated.

For $a\ge0$ put $e_0=1$ and define, successively for $j\ge1$,
\begin{equation}\label{rec}
 x_j=e_{j-1}-a,\qquad
 e_j=\min\left(\{1\}\cup
 \left\{\frac{\sum_{i\in S}x_i}{|S|-1}:
 S\subseteq\{1,\dots,j\},\ |S|\ge2\right\}\right).
\end{equation}
Write $a_p$ for the unique zero of $x_p(a)$. We verify existence
and uniqueness below. The exponent $x_j$ specifies the scale of the
$j$th gap. The role of $e_j$ is to give a threshold exponent for
distances already ordered after the first $j$ passes.

\begin{theorem}\label{main}
For every fixed positive integer $p$,
\[
 W_p(n)=\Theta_p(n^{1+a_p}).
\]
For $p\ge3$ a deterministic construction attains this order with
$h_i=\Theta_p(n^{x_i(a_p)})$ for $1\le i\le p$.
\end{theorem}

\begin{theorem}\label{growing}
As $p=p(n)\to\infty$ with $p=o((\log n/\log\log n)^2)$,
\[
 \log\bigl(W_p(n)/n\bigr)=(1+o(1))\,\frac{\log n}{\sqrt p}.
\]
\end{theorem}

\paragraph{Evaluating the recurrence.}
As $j$ increases, the available subsets in \eqref{rec} increase,
so both $e_j$ and $x_j$ are nonincreasing in $j$.
For any given cardinality only the final indices of the prefix are
needed to minimize the numerator. As a function of $a$, each $x_j$
is the minimum of finitely many affine functions with rational
coefficients and slopes at most $-1$. This follows inductively by
distributing positive sums over finite minima. Thus $x_j$ is continuous
and strictly decreasing, with $x_j(0)=1$ and $x_j(1)\le0$.
Its unique zero is rational. For $p\ge3$, $x_3(1)=-1$ gives $a_p<1$.
For these $p\ge3$, every $x_j(a_p)$ with $j<p$ is positive. Indeed, if one vanished,
$e_{j-1}=a_p<1$ would have a minimizing subset. Adjoining the
zero term would strictly decrease its positive quotient, giving
$x_{j+1}<0$ and contradicting $x_p=0$.

\begin{center}
\begin{tabular}{ccl}
\toprule
Budget $p$ & $1+a_p$ & Gap exponents at the root \\
\midrule
1 & $2$ & $0$\\
2 & $2$ & $0,0$ (one pass suffices)\\
3 & $5/3$ & $(1,1,0)/3$\\
4 & $11/7$ & $(3,3,2,0)/7$\\
5 & $35/23$ & $(11,11,10,4,0)/23$\\
6 & $28/19$ & $(10,10,10,6,3,0)/19$\\
\bottomrule
\end{tabular}
\end{center}
For example, at $a=4/7$ the first two exponents are $3/7$,
so $e_2=6/7$ and $x_3=2/7$. All three indices give $e_3=4/7$,
hence $x_4=0$.

\paragraph{Earlier bounds.}
Poonen~\cite[Theorems~1--3]{poonen} established the $1/\sqrt p$
scale in the excess exponent up to constants. Poonen's upper construction
extends the length-dependent construction of Chazelle recorded in
\cite[nonuniform proof of Theorem~3, p.~220]{is}.
Plaxton and Suel~\cite[Theorem~4.1 and Section~5]{ps} obtained a lower
bound with excess exponent $1/((2+\varepsilon)\sqrt p)$ and a
polylogarithmic loss, for each fixed $\varepsilon>0$.
Zhao and Ni~\cite[Theorem~3.1]{zn} study complete product grids
under restrictions on the generators. We allow arbitrary decreasing
tables. Locators refer to the linked versions of the papers.

Poonen~\cite[Lemma~18]{poonen} and Plaxton and Suel~\cite[Lemma~4.1]{ps}
construct difficult inputs using selected ranges of gap sizes.
Our lower bound treats each range of distances separately. It combines
simultaneous modular approximation, as in Zang~\cite[Theorem~1 and Lemma~2]{zang}
and Zhao and Ni~\cite[Theorem~B.3 and Corollary~C.2]{zn}, with
gap-dependent tolerances and a permutation already ordered at the
selected gaps. This leads to the subset minima in \eqref{rec}.
For the converse we use the classical relation between pass costs
and nonnegative sums of gaps~\cite[Lemma~1]{is}.
The main construction makes all the required prefix estimates hold
at once by a polynomial interpolation argument.

\section{A lower bound at each scale}\label{local-section}

An array is $h$-ordered if entries increase along each residue class
of positions modulo $h$. We recall the order preservation argument
of Poonen~\cite[Propositions~1--2 and Lemma~1]{poonen}. Compare
two copies of an $h$-ordered array, padding the first by $h$ leading
negative infinities and the other by $h$ trailing positive infinities.
The first row is coordinatewise at most the second. Sorting the chains
at any gap preserves this inequality by monotonicity of order statistics.
The sentinels stay fixed, and translating positions merely relabels
residue classes. Removing the padding shows that the pass preserves
$h$-order. Furthermore, an array ordered at several gaps is ordered
at every positive distance obtained as a sum of these gaps with repetitions, by following
a path of forward steps between the two positions.

Fix a table $H$, let $nT$ be its worst comparison count and put
$B=1000(T+1)$ and $D=8\pi+1$.
\begin{lemma}\label{local}
For every real $2\le Q\le n$,
\[
 \lfloor Q\rfloor\le
 \prod_{h\in H:\ Q/B\le h<Q}\lceil8\pi Q/h\rceil .
\]
\end{lemma}
\begin{proof}
Put $q=\lfloor Q\rfloor$ and let $\|u\|_{\mathbb R/\Z}$ denote distance to the nearest integer. If the product is smaller than $q$, partition the unit interval for each indicated coordinate $h$ into $\lceil8\pi Q/h\rceil$ equal bins. Two of the $q$ vectors $(\{rh/q\})_h$, $0\le r<q$, share a box. Their positive index difference $k<q$ satisfies $\|kh/q\|_{\mathbb R/\Z}\le h/(8\pi Q)$ for every indicated gap.

Divide the input into full consecutive blocks of length $q$ and an increasing remainder. Use the largest keys for the remainder and give successive full blocks increasing disjoint sets of keys. Within each full block rank the positions $0\le i<q$ by the scores
\[
 i+\sigma 2Q c_i,\qquad c_i=\cos(2\pi ki/q),\quad \sigma\in\{-1,1\},
\]
with ties broken by position. The perturbation changes by at most $4\pi Q\|kh/q\|_{\mathbb R/\Z}\le h/2$ over an indicated gap. Longer gaps with $h\ge Q$ cross block boundaries. Consequently all table gaps $h\ge Q/B$ are ordered, for either choice of sign.

Here $\sum c_i=0$ and $\sum c_i^2\ge q/2$ by summing roots of unity, including the case $2k=q$. Hence $\sum_{i<j}(c_i-c_j)^2\ge q^2/2$. Pairs of difference at most $1/2$ in absolute value contribute at most $q^2/8$ and each other pair contributes at most 4. At least $3q^2/32$ pairs have difference exceeding $1/2$ in absolute value. Each such pair is inverted under one sign, since $j-i<Q$. One sign therefore gives at least $3q^2/64$ inversions per block, and there are at least $n/(2q)$ full blocks. Since $q\ge Q/2$, there are at least $3nQ/256$ inversions.

All table gaps at least $Q/B$ have ordered chains and keep them by order preservation. Thus every exchange has distance less than $Q/B$. An exchange at distance $h$ removes at most $2h-1$ ordinary inversions, by inspecting the two endpoints and the positions between them~\cite[Proposition~5]{poonen}. Straight insertion can be implemented as adjacent exchanges within a chain, each charged to a comparison. Thus at least $3nB/512>nT$ comparisons are necessary, a contradiction.
\end{proof}

\subsection{From local products to the recurrence}
Write the gaps $h_1>\cdots>h_s=1$ and put
\[
 F_j=\min\left(\{n\}\cup\left\{\left(\prod_{i\in S}h_i\right)^{1/(|S|-1)}:
 S\subseteq\{1,\ldots,j\},\ |S|\ge2\right\}\right).
\]
Here $F_0=n$. For every $1\le j\le s$ we claim $h_j\ge F_{j-1}/(6D^3B)$. If $3DBh_j>n$ this is immediate. Otherwise take $Q=3DBh_j$ in Lemma~\ref{local}. The $k$ contributing gaps all precede $j$. There must be at least one, and $\lfloor Q\rfloor\ge Q/2$ together with $\lceil8\pi Q/h\rceil\le DQ/h$ bounds their product by $2D^k Q^{k-1}$. A single contributing gap would be at most $2D$, impossible since each is at least $3Dh_j$. Thus $k\ge2$, so $(2D^k)^{1/(k-1)}\le 2D^2$ and $F_{j-1}\le 2D^2Q$ as required.

Taking logarithms to base $n$, monotonicity of the minimum in each coordinate gives by induction $\log_n h_j\ge x_j(a)$ for $a=\log_n(6D^3B)$. Since $h_s=1$, $x_p(a)\le x_s(a)\le0$ when $s\le p$. Hence $a\ge a_p$. As $T\ge(n-1)/n\ge1/2$, we have $T+1\le3T$. Thus, with $c=1/(18000D^3)$,
\begin{equation}\label{lower}
 W_p(n)\ge c n^{1+a_p}.
\end{equation}

\section{Coverage and comparison counts}\label{cover}

For $p=1,2$ insertion sort alone supplies the required upper bound.
Assume $p\ge3$ and evaluate \eqref{rec} at $a=a_p$ throughout
the constructions. We have $x_p=0$ and $x_i>0$ for $i<p$.
For a prefix $1\le j<p$ with $e_j<1$ we have
\begin{equation}\label{active}
 \sum_{i\le j}(e_j-x_i)_+=e_j,\qquad e_j>x_j ,
\end{equation}
where $z_+=\max(z,0)$. Indeed, on each subset $S$ of at least two indices
the sum of $e_j-x_i$ is at most $e_j$, with equality at a minimizing subset.
The empty set and singletons give strictly less. Maximizing over subsets
proves the identity. At least two summands are positive and one is at
the last index, by monotonicity of the $x_i$.

We will construct distinct integer gaps $h_i\ge n^{x_i}$, $1\le i\le p$,
with $h_p=1$. For each $j<p$ with $e_j<1$ we seek a number $U_j$
such that every integer at least $U_j$ is a nonnegative integer
combination of $h_1,\ldots,h_j$. When $e_j=1$, including $j=0$,
set $U_j=n$. In the latter case only a vacuous assertion about
distances below $n$ is needed.

\begin{lemma}\label{count}
If $U_j\le C n^{e_j}$ for all $0\le j<p$ with $C\ge1$, then
sorting the gaps in decreasing order and discarding gaps at least $n$
gives a worst-case comparison count at most $2Cp n^{1+a_p}$.
\end{lemma}
\begin{proof}
At an actual pass let $j+1$ be the smallest original index of any gap
still unused and not discarded. The current gap $h$, being the largest
remaining one, is at least $h_{j+1}\ge n^{x_{j+1}}$. All the first $j$
gaps are ordered, including discarded gaps for which the assertion
is vacuous. Thus all pairs at distances at least $U_j$ are ordered.
A discarded gap cannot occur in a nonnegative representation of a
distance below $n$.

Each inversion within an $h$-chain therefore has distance $kh<U_j$
for some integer $k\ge1$. Counting distances from each start gives
at most $nU_j/h$ inversions, as in the missing-multiples bound
of~\cite[Theorem~4.1]{zn}. Insertion sort makes one successful comparison
per such inversion and at most $n$ further tests. Since
$e_j-x_{j+1}=a_p$, this costs at most $2Cn^{1+a_p}$ per pass.
\end{proof}

\section{Explicit gaps for a fixed budget}\label{fixed}

Choose a positive common denominator $N$ of $a_p$ and all $x_i$.
Put $d_i=Nx_i$ and, for $1\le i<p$, define
\[
 c_i=p-i,\qquad P_i(X)=(1+c_i X)^{d_i}.
\]
Thus $0<d_i<N$ for $i<p$. We shall evaluate all these polynomials
at one positive integer $t$ depending on $n$.

Fix a prefix $1\le j<p$ with $e_j<1$. Write
$D_j=Ne_j=N(x_{j+1}+a_p)$, an integer, and abbreviate $D=D_j$.
Let $J=\{i\le j:d_i<D\}$. By \eqref{active}, $j\in J$ and
$\sum_{i\in J}(D-d_i)=D$. For a positive integer $s$, let $V_s$
denote the rational polynomials of degree strictly below $s$.

\begin{lemma}\label{poly}
For every such prefix the following linear map is an isomorphism.
\[
 \Phi_j:\bigoplus_{i\in J}V_{D-d_i}\longrightarrow V_D,
 \qquad (A_i)_{i\in J}\longmapsto\sum_{i\in J} A_i P_i .
\]
\end{lemma}
\begin{proof}
The dimensions are equal. If a linear functional $L$ on $V_D$
annihilates the image, consider
\[
 f(y)=L\big((1+yX)^{D-1}\big).
\]
For $i\in J$ and $0\le k<D-d_i$, the $k$th derivative at $y=c_i$
vanishes. In fact the differentiated polynomial at this point is a scalar
multiple of $X^k(1+c_iX)^{D-1-k}$. This is divisible by $P_i$ with
quotient of degree less than $D-d_i$. Thus $f$ has at least $D$ zeros
counted with multiplicity at the distinct nodes $c_i$, and degree below
$D$. It vanishes identically. Its coefficient of $y^k$ is
$\binom{D-1}{k}L(X^k)$, so $L=0$. This proves surjectivity.
\end{proof}

For each required prefix let $\Delta_j$ be the absolute determinant
of the integer matrix of $\Phi_j$ in the monomial bases. Define
\[
 M=\prod_{\substack{1\le j<p\\e_j<1}}\Delta_j,
 \quad t=M\left\lceil\frac{n^{1/N}}M\right\rceil,
 \quad h_i=P_i(t)\ (i<p),\qquad h_p=1 .
\]
An empty product equals one. Each $\Delta_j$ is positive by
Lemma~\ref{poly}, and $M$ is independent of $n$. Hence
$t\sim n^{1/N}$ for fixed $p$. The positive exponents $d_i$ are
nonincreasing and the $c_i$ decrease strictly. Therefore the gaps
already decrease strictly and satisfy $n^{x_i}\le h_i=O_p(n^{x_i})$.
They are all below $n$ for sufficiently large $n$.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Fix a required prefix as above. Write $m=h_j$, $\Delta=\Delta_j$.
We have $m\equiv1\pmod\Delta$ and $m<t^D$ for sufficiently large
$n$, since $d_j<D$. Given $0\le v<m$, choose $0\le r<\Delta$ with
$r\equiv v\pmod\Delta$. Then
\[
 u=(v-rm)/\Delta\in\Z,\qquad |u|\le m<t^D .
\]
Write $u=U(t)$ with $U\in V_D$ having integer coefficients of magnitude
less than $t$, by expanding $|u|$ in base $t$ and applying its sign.

Apply $\Delta\Phi_j^{-1}$ to $U$. This is the adjugate matrix up to sign,
so each resulting polynomial $A_i$ has integer coefficients bounded by
$O_p(t)$ and degree below $D-d_i$. Evaluating at $t$ gives integers
$b_i=A_i(t)$ with
\[
 \sum_{i\in J}b_i h_i=\Delta u\equiv v\pmod m,
 \qquad |b_i|\le C_p t^{D-d_i}.
\]
Here one sums the geometric progression up to degree $D-d_i-1$,
and the constant can be chosen over all required prefixes and residues.

Add $\lceil C_p t^{D-d_i}\rceil$ to each coefficient $b_i$.
This translates every represented residue by the same amount, so all
residues are still covered. The new coefficients are nonnegative and each
representative is $O_p(t^D)$ since $h_i=O_p(t^{d_i})$. Every integer
above the largest representative is attained by adding copies of $m$,
itself a prefix gap. Thus $U_j=O_p(n^{e_j})$ at every required prefix.
Lemma~\ref{count} and \eqref{lower} give the result.
\end{proof}

\paragraph{Four passes.}
A smaller example uses even $t\sim n^{1/7}$ and gaps
$t^3+t,t^3+1,t^2,1$. The first two have difference $t-1$ and
$\gcd(t-1,t^3+1)=\gcd(t-1,2)=1$.
Multiples of one cover all residues modulo the other with representatives
of size $O(t^6)$. Modulo $t^2$, their residues $t$ and $1$ give
all classes with at most $t-1$ copies of each gap, hence representatives
of size $O(t^4)$. The four passes therefore cost
$O(n^2/t^3+nt^4)=O(n^{11/7})$.

\section{Uniform bounds for growing budgets}\label{unif}

The determinants above can grow with $p$. We give a separate construction
whose losses are polynomial in $p$ and $\log n$.
For all sufficiently large $n$ and $3\le p\le(\log n)^2$ put
$K=\lceil(\log n)^6\rceil$ and $H_i=n^{x_i}$. Independently choose
$h_i$ for $i<p$ uniformly among the primes in $[K H_i,2K H_i]$.
Again $h_p=1$. By the prime number theorem there are
$\gg K H_i/\log n$ choices with an absolute constant, uniformly in $i$,
since $K\le K H_i\le Kn$. A union bound over pairs gives probability
$O(p^2\log n/K)=o(1)$ of any duplicate.

Fix $j<p$ with $e_j<1$. Put $m=h_j$ and
\[
 I_j=\{i<j:x_i<e_j\},\qquad L_i=\lceil n^{e_j-x_i}\rceil
 \quad(i\in I_j).
\]
By \eqref{active}, $I_j$ is nonempty and
\[
 \prod_{i\in I_j}n^{e_j-x_i}=H_j,\qquad 2\le L_i\le\lceil H_j\rceil.
\]
For given gaps let $A$ be the image of the integer box $0\le b_i<L_i$
under $b\mapsto\sum_{i\in I_j}b_i h_i\pmod m$.
Let $P_j$ be the probability that two independent uniform box points
give the same residue, conditional on the gaps. Cauchy--Schwarz applied
to the residue probabilities gives $|A|\ge1/P_j$.

\begin{lemma}\label{diam}
If $|A|\ge\eta m$ and $A-A$ generates $\Z/m\Z$, then each residue
has a representative $\sum_{i\in I_j} b_i h_i$ with
$0\le b_i\le 2\lceil2/\eta\rceil(L_i-1)$.
\end{lemma}
\begin{proof}
In the undirected Cayley graph with steps in $A-A$, take a shortest
path. Translates of $A$ at alternate vertices are disjoint, since an
overlap would give a shortcut. At most $1/\eta$ such translates fit,
so the diameter is at most $r=\lceil2/\eta\rceil$. Starting at zero,
each step uses coefficients of absolute value at most $L_i-1$.
All residues thus have signed representations with coefficients bounded
in magnitude by $r(L_i-1)$. Adding the same vector $(r(L_i-1))_i$
to all representations translates the group to itself and gives the claim.
\end{proof}

\begin{proposition}\label{primebound}
Uniformly in the stated range,
\[
 W_p(n)=O\bigl(p^3K^2 n^{1+a_p}\bigr).
\]
\end{proposition}
\begin{proof}
We estimate $\E(mP_j)$ under the original independent prime draws.
Let $\delta$ be the difference of two independent uniform box points.
Conditional on $m$, the event $\delta=0$ has probability at most
$1/H_j$ and contributes at most $2K$ to the expectation of $m$ times
the collision indicator. For $\delta\ne0$, choose an index $i$
with $\delta_i\ne0$ as a function of $\delta$. Then
$|\delta_i|\le L_i-1<H_j\le m$, so $\delta_i$ is a unit modulo
the prime $m$. Conditional on $\delta$ and all gap draws except $h_i$,
a collision prescribes one residue class for $h_i$ modulo $m$.
At most $1+KH_i/m\le3KH_i/m$ integers of its interval have that
residue, since $m\le2KH_j\le2KH_i$. Dividing by the number of
available primes bounds the conditional probability by
$O(\log n/m)$. Hence $\E(mP_j)=O(K)$.

Markov's inequality with a sufficiently large constant $C$ makes the
probability that any required prefix violates $mP_j\le CpK$ at most
$1/4$. The probability of a duplicate tends to zero, so there is a
simultaneous choice of distinct primes satisfying all these bounds.
Every image contains zero and a unit modulo $m$. Lemma~\ref{diam}
applies with $\eta=1/(CpK)$. Since $L_i-1<n^{e_j-x_i}$ and
$h_i\le2Kn^{x_i}$, the representatives are bounded by
$O(p^2K^2 n^{e_j})$. Adding copies of $m$ yields that threshold for
the prefix. Lemma~\ref{count} now proves the estimate. Randomness
has selected one table that works on every input.
\end{proof}
\section{Asymptotics of the recurrence}
Put $R_p=1/a_p$. For a variable $R>0$ write $v_j=R x_j(1/R)$. Then the recursion is
\[
 v_j=\min\left(\{R\}\cup\left\{\frac{\sum_{i\in S}v_i}{|S|-1}:S\subseteq\{1,\dots,j-1\},\ |S|\ge2\right\}\right)-1 .
\]
Thus $v_p\le0$ exactly when $R\le R_p$.
\begin{lemma}
For $p\ge 7$, $\sqrt{p+3}-2\le R_p\le\sqrt p$. The upper bound holds for every $p\ge1$.
\end{lemma}
\begin{proof}
Take $R=R_p$. For $0<t<R$ the sum of $(t-v_i)$ over $t-1<v_i<t$ is at least $t$. For $t<1$ the point $v_p=0$ suffices. For $1\le t<R$, take the first $j$ with $v_j\le t-1$. The minimum defining $v_j+1$ is at most $t<R$ and thus attained by a subset of earlier indices. The sum of $t-v_i$ over this subset is at least $t$. Every earlier $v_i$ exceeds $t-1$ by the choice of $j$, so dropping nonpositive terms proves the claim. Integrating with respect to $t$, each index contributes at most $\int_0^1 u\,du=1/2$. Hence $R^2\le p$.

Conversely put $R=\sqrt{p+3}-2>1$ and $F(v)=v^2+4v$. Place $p-1$ points at the positive solutions of $F(v)=i$, $1\le i\le p-1$, clipping each from above to $R-1$. Append zero and list the resulting $p$ points $w_j$ in nonincreasing order. For every $1\le t<R$, the unclipped points in $(t-1,t)$ contribute
\[
 \sum_{t-1<w<t}(t-w)\ \ge\ \int_{t-1}^t(t-v)(2v+4)\,dv-1
 =t+\tfrac13.
\]
Indeed, for each $u\in(t-1,t)$, the count in $(t-1,u]$ differs from $F(u)-F(t-1)$ by at most 1, and integrating this count gives the sum. Here $F(R)=p-1$. Clipping cannot reduce this sum because $R-1>t-1$.

For each $w_j<R-1$ apply the inequality at $t=w_j+1$. The contributing points all precede $j$, and there are at least two since each contributes less than 1. They witness a subset with quotient at most $w_j+1$. For $w_j=R-1$ the cap $R$ suffices. Induction by coordinatewise monotonicity now gives $v_j\le w_j$ for every $j$, so $v_p\le0$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{growing}]
The lemma gives $a_p=(1+O(p^{-1/2}))/\sqrt p$. In the growing range of Theorem~\ref{growing}, the logarithm of the extra factor in Proposition~\ref{primebound} is $O(\log\log n)=o(\log n/\sqrt p)$. Combining with \eqref{lower} proves the theorem.
\end{proof}

\paragraph{The unrestricted question.}
At the transition $p\asymp(\log n/\log\log n)^2$ the logarithm of the
extra factor in Proposition~\ref{primebound} is comparable to
$(\log n)/\sqrt p$. Thus Theorem~\ref{growing} stops short of this range.
For unrestricted budgets the lower bound
$\Omega(n(\log n/\log\log n)^2)$ of Poonen~\cite[Theorem~4]{poonen}
and the $O(n\log^2 n)$ upper bound of Pratt~\cite[Chapter~3]{pratt},
also proved in~\cite[Proposition~4]{poonen}, still leave a gap.

\section*{Acknowledgment of AI assistance}
OpenAI models were used extensively to develop the arguments and
constructions, draft the manuscript, check the proofs and references,
and test finite examples. The proofs do not depend on those tests.

\end{document}